\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarks=false]{hyperref}
\newcommand{\C}{\mathbb C}

\allowdisplaybreaks
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\lc}{\operatorname{lc}}
\newtheorem{theorem}{Theorem}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\title{Recovering binary forms of splitting type\\from determinant ideals}
\author{Pengcheng Chen}\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $G$ be a binary form of degree $d\ge3$ over $\C[T]$ with
nonconstant discriminant. A vertex $H$ of degree $d$ in its
solution graph determines a presentation of splitting type.
For a solution direction $E$ outside the closed neighbourhood of
$H$, the unordered row of determinant ideals from $E$ to the $d$
neighbours of $H$ determines the form with $H$ and $E$ marked,
up to a change of basis and constant scaling. We characterize the
rows that occur and construct an inverse. A degree gap controls
the possible changes of presentation.

For $d\ge5$, any $d-1$ entries determine the entire row. The proof
compares two possible completions and treats quintics separately.
We give finite recovery procedures, including a search by univariate
factorization that retains all root multiplicities. Two deletions
can lose even the unmarked class. In degrees three and four one
deletion can do so. These bounds require no classification of
extra solutions. For a specified list of solutions we also give
direct recovery formulas.
\end{abstract}

\section{The marked problem}
Let $A=\C[T]$. A binary form $G\in A[X,Y]$ has degree $d\ge3$
and $\disc G\notin\C$. A vertex is a column $v\in A^2$ with
$G(v)\in\C^\times$, modulo constant multiples. Each column is
unimodular. Write $[v,w]=\det(v,w)$ and join two vertices if
$[v,w]\in\C^\times$. The principal ideal $([v,w])$ is independent
of representatives. Different vertices have nonzero determinant,
since proportional unimodular columns differ by a unit.
For $c\in\C^\times$ and $L\in\GL_2(A)$ we use
\[
 \disc(cG\circ L)=c^{2d-2}\det(L)^{d(d-1)}\disc G.
\]
Indeed the discriminant is, up to convention, the product of squared
brackets of the linear factors over a splitting field. Each bracket
acquires one determinant, and scaling one factor gives the stated
power of $c$. Thus the discriminant changes only by a unit here.
Mark an ordered pair $(H,E)$ of distinct nonadjacent vertices such
that $H$ has $d$ neighbours $B_1,\ldots,B_d$. Two marked forms
$(G,H,E)$ and $(G',H',E')$ are equivalent if some $L\in\GL_2(A)$
takes $H$ to $H'$ and $E$ to $E'$ and satisfies $G'\circ L=cG$
for some $c\in\C^\times$. Unmarked equivalence drops both conditions
on the directions. Neither equivalence allows a substitution in $T$.
Record only the unordered multiset
\[
              \mathcal D=\{\,([E,B_i]):1\le i\le d\,\}.
\]
Call a row \emph{admissible} if it arises in this way.
In particular $([E,H])$ is not part of the data. Call a vertex
of degree $d$ a full vertex, and a vertex outside the closed
neighbourhood of $H$ an extra vertex relative to $H$.

For splitting-type Thue equations see Ziegler~\cite{Z07,Z10}.
The expansion below also appears in Chen~\cite[Lemma~2.1]{Chen}.
The full-row test in Section~2 and the changes of presentation
in Section~3 apply to every admissible marking. Section~4 supplies
the lower bounds. The one-deletion theorem in Section~\ref{sec:omit}
uses only the full-row test and a degree gap for its uniqueness
assertion. The list in Section~\ref{sec:list} supplies a separate
direct algorithm. Section~8 specifies the consequences of assuming
that the list is exhaustive.

\begin{lemma}[Recognition]\label{rec}
Every vertex has at most $d$ neighbours. A vertex with $d$ neighbours
can be made $H=[1:0]$ with
\[
 F_K(X,Y)=\prod_{i=1}^d(X-k_iY)+Y^d,\qquad B_i=[k_i:1],
\]
where the $k_i\in A$ are distinct and some difference is nonconstant.
Conversely every such presentation satisfies the discriminant
condition and has this vertex and these neighbours.
\end{lemma}
\begin{proof}
Take a representative $v$ of the vertex with $G(v)=1$ and complete
it to a basis $v,w$. Each neighbour has a unique representative
$kv+w$. Thus $h(Z)=G(Zv+w)$ is monic of degree $d$ and takes nonzero
constant values at the corresponding parameters. Given $d$ of them,
not all their differences can be constant. Otherwise interpolation
of $h(Z+k_1)-Z^d$ at the $d$ distinct constants $k_i-k_1$ would
make the transformed form constant, contrary to its discriminant.
Parameters in different classes modulo constants have equal values
since their difference divides the difference of their values.
Comparison across classes now gives a common value $b$ for all
neighbours. Thus there are exactly $d$ and $h-b$ splits. Dividing
$w$ and the parameters by a $d$th root of $b$ gives the assertion.

Conversely put $\Delta_i=\prod_{j\ne i}(k_i-k_j)$ and
$S_i=\deg\Delta_i$. Each $S_i$ is positive, since for each $i$
at least one difference from $k_i$ is nonconstant.
In $F_K(Z,1)=0$ substitute $Z=k_i+u/\Delta_i$. This gives
$1+u\prod_{j\ne i}(1+u/(\Delta_i(k_i-k_j)))=0$, with simple
initial root $-1$ at infinity. Lifting recursively in $T^{-1}$
gives roots $\alpha_i$ with $\deg(\alpha_i-k_i)=-S_i$.
Here and below a Laurent series has its highest exponent as degree,
with $\deg 0=-\infty$. The root differences have the degrees of the
$k_i-k_j$. Hence $\deg\disc F_K=2\sum_{i<j}\deg(k_i-k_j)>0$.
The asserted neighbours are immediate.
\end{proof}

\section{Intrinsic test and reconstruction}
\begin{theorem}\label{row}
The row $\mathcal D$ is a complete invariant of the marked problem.
More precisely, let $p_1,\dots,p_d$ be monic generators of a proposed
row of nonzero ideals and put $P=\prod p_i$. The row occurs if and
only if the following tests pass.
\begin{enumerate}
\item $\deg P=dn$ for an integer $n>0$. Take the monic Laurent
$d$th root at infinity and its polynomial part $Q=[P^{1/d}]_+$.
Require $\beta=Q^d-P\in\C^\times$.
\item There are constants $a_i\in\C^\times$, $a_1=1$, with
$a_i p_i\equiv p_1\pmod Q$.
\item The polynomials $h_i=(p_1-a_ip_i)/Q$ are distinct and some
difference is nonconstant.
\end{enumerate}
If they pass, choose $\rho^d=-1/\prod_i a_i$. An inverse is
\[
             K=\{\rho h_i\},\qquad H=[1:0],\quad
             E=[\rho p_1:Q],\qquad G=F_K .
\]
\end{theorem}
\begin{proof}
The row is invariant since a change of basis multiplies all
determinants by a unit. In the coordinates of Lemma~\ref{rec} put
$E=[X:Y]$, $F_K(X,Y)=1$. Here $Y$ is nonconstant by the assumption
on $E$. Write
\[
        X-k_iY=u_i p_i,\qquad u_i\in\C^\times,\qquad
        \Big(\prod_i u_i\Big)P=1-Y^d.
\]
Writing $y=\lc Y$, monicity gives $\prod_i u_i=-y^d$ and
$P=(Y/y)^d-y^{-d}$. The monic $d$th root has polynomial part $Y/y$
because the binomial correction has degree $-(d-1)\deg Y<0$.
This proves the first test and recovers the missing ideal $(Y)$.

Each $p_i$ is invertible modulo $Q$ because $P\equiv-\beta\bmod Q$.
Consequently the constants in the second test are unique, and
$a_i=u_i/u_1$ work. Use full remainders even for repeated roots of
$Q$. Equal generators would give equal $a_i$ and hence equal $h_i$.
Subtraction gives
\[
      h_i=(k_i-k_1)y/u_1,\qquad (u_1/y)^d=-1/\prod_i a_i.
\]
So the third test holds. With $\rho=u_1/y$ the output is the
translation of the original centres by $-k_1$. The extra direction
becomes $[X-k_1Y:Y]=[\rho p_1:Q]$. Any other choice of $\rho$ multiplies
all centres and the first coordinate by the same $d$th root of unity,
an allowed change. Explicitly, changing the reference to $j$ permits
$a'_i=a_i/a_j$, $h'_i=(h_i-h_j)/a_j$ and $\rho'=\rho a_j$.
This translates all centres by $-\rho h_j$ and acts on the extra
column by the same shear.

Conversely the displayed output satisfies
$\rho p_1-\rho h_i Q=\rho a_i p_i$ and
$F_K(\rho p_1,Q)=-P+Q^d=\beta$. This gives the required direction
outside the closed neighbourhood, and Lemma~\ref{rec} completes
the proof. Reordering the input gives the same marked class by the
necessity argument applied to this output.
\end{proof}

\paragraph{Independent checks on the row test.}
In degree three the rows with generators
\[
 \{1,T^3-1,T^3+1\},\qquad
 \{1,(T-1)(T^2-T+1),(T+1)(T^2+T+1)\}
\]
both give $P=T^6-1$ and $Q=T^2$. The first is realized by
$K=\{0,T,-T\}$ and $[1:T^2]$. The second passes proportionality
at $T=0$, but the last two generators have nonzero linear terms
and the second test fails modulo $T^2$.
The row $\{1,1,T^3-1\}$ passes the first two tests but gives two
equal centres. Taking $p_i=T-\zeta_i$ for all cube roots of unity
instead gives $Q=T$ and $a_i=\zeta_1/\zeta_i$. The $h_i=1-a_i$
are distinct constants, so nonconstancy must also be checked.
\paragraph{Forgetting the marks.}
For forms admitting such a pair, unmarked equivalence is equivalent
to the existence of a common row among their admissible markings.
An equivalence transports a marking. Conversely one common row gives
an equivalence by the theorem. Different choices of a marking on
one form need not give identical observations. For example, let
$K=\{0,1,-1-T\}$. For the marks $([1:0],[1:T])$ the row is
generated by $1,T-1,T^2+T+1$. With marks $([0:1],[-1-T:1])$
the neighbours of $[0:1]$ are $[1:0],[1:1],[1:T]$, giving
$1,T+2,T^2+T+1$.

\section{Full vertices and changes of presentation}\label{sec:full}
The following argument uses only the Laurent expansions in
Lemma~\ref{rec}. We write $\mu_j$ for the group of $j$th roots of unity.

\begin{lemma}\label{gap}
For every extra vertex $[X:Y]$ with $n=\deg Y>0$ there is a unique
$i$ with $\deg(X-k_iY)<n$. The row has one entry of degree $n-S_i$
and the others have degrees $n+\deg(k_i-k_j)$, $j\ne i$.
In particular its shortest entry singles out $i$.
For this $i$ include $B_i$ at height $n=0$. Two distinct vertices
assigned to $i$ have different heights, and for heights $n<n'$
their determinant has degree
\[
                       n'-(d-1)n-S_i .
\]
Every extra vertex has degree at most two in the solution graph.
\end{lemma}
\begin{proof}
The Laurent degrees of the $d$ factors $X-\alpha_jY$ sum to zero.
Their pairwise differences have positive degree $n+\deg(k_j-k_l)$.
Thus precisely one factor has negative degree, say that for $i$.
For $j\ne i$ the degree is $n+\deg(k_i-k_j)$ by subtraction.
Consequently
\[
 \deg(X-\alpha_iY)=-(d-1)n-S_i,\qquad
 \deg(X-k_iY)=n-S_i
\]
for $n>0$, since the two terms in the latter comparison differ
in degree by $dn$. This proves the row assertion. The first
identity also holds at $B_i$ for $n=0$.

In the determinant replace $X$ and $X'$ by $X-\alpha_iY$ and
$X'-\alpha_iY'$. Equal heights would give a polynomial determinant
of negative degree, forcing the same vertex. For $n<n'$ the term
of higher degree gives the formula. For different indices $i,j$
and at least one positive height the determinant has degree
$n+n'+\deg(k_i-k_j)>0$, by expanding around $k_i,k_j$.
An extra vertex has no edge to $H$ and at most one neighbour of
smaller and one of larger height at its own index.
\end{proof}

If the ideal $([E,H])=(Q)$ is supplied, any one missing row entry
can be recovered in every degree. At most one entry is a unit by
Lemma~\ref{gap}, so at least one known generator $p$ is nonconstant.
The remainder of $Q^d$ modulo $p$ is $\beta$ for monic $Q$.
Divide $Q^d-\beta$ by the product of the known monic generators.
Without a promise of validity, first reject constant $Q$ or
observations with no nonconstant generator. Require a constant
nonzero remainder and a polynomial quotient and apply Theorem~\ref{row} to the completed
row, also comparing the reconstructed $Q$ with the one supplied.
The missing ideal here is one of the $([E,B_i])$, while $([E,H])$
is given separately.

\begin{prop}\label{second}
Besides $H$, at most one vertex is full. It occurs exactly when,
after translating that centre to zero,
\begin{equation}\label{special}
 K=\{0\}\cup C\cup\{U\},\qquad C=\mu_d\setminus\{r,s\},
 \quad r,s\in\mu_d,\quad r\ne s,\quad\deg U>0.
\end{equation}
It is $[0:1]$ and its unique extra neighbour relative to the
original $H$ is $[1:(r+s-U)/(rs)]$.
\end{prop}
\begin{proof}
By Lemma~\ref{gap} only a $B_i$ can be a second full vertex.
If the class of $k_i$ modulo constants has size $b$, it has $b$
basic neighbours including $H$. It has at most one extra neighbour,
necessarily of height $S_i$. Thus $b=d-1$ is required. Translate
$k_i$ to zero, write $C$ for the $d-2$ nonzero constants and $U$
for the one nonconstant centre. An extra neighbour must have the
form $[1:Y]$. Its constant value is one by reduction modulo $Y$, so
\[
          (1-UY)\prod_{c\in C}(1-cY)=1-Y^d.
\]
This forces $\prod_{c\in C}(1-cZ)\mid 1-Z^d$ in $\C[Z]$.
Indeed a nonzero remainder would still have smaller degree after
substituting the nonconstant $Y$. Hence $C$ has exactly the stated
form and cancellation yields $Y=(r+s-U)/(rs)$. Conversely this
polynomial gives the required neighbour.

If two origins in the constant class worked, their difference and
its negative would both be in $\mu_d$, requiring even $d$.
Normalize the two origins to $0,1$ by their difference. Every
other point $z$ in the class would have $z,z-1\in\mu_d$ and
hence would be one of the two primitive sixth roots of unity.
For $d\ge6$ there are $d-3>2$ such points, and for $d=4$ neither
sixth root belongs to $\mu_4$. This proves uniqueness.
\end{proof}

\begin{theorem}\label{changes}
Two presentations are equivalent without marks precisely up to
the affine operations $K\mapsto aK+b$, $a\in\mu_d$, $b\in A$,
and, only in \eqref{special}, the additional operation
$U\mapsto r+s-U$ keeping $C$ fixed.
\end{theorem}
\begin{proof}
An equivalence fixing $H$ has, up to a scalar, the action
$(X,Y)\mapsto(aX+bY,Y)$. It takes neighbours to neighbours, so
$K'=aK+b$. Comparing the value at a neighbour and at $H$ forces
$a^d=1$, which also suffices. Otherwise Proposition~\ref{second}
applies. With $J(X,Y)=(Y,X)$ we have
\[
 F_K\circ J=F_{K^*},\qquad
 K^*=\{0\}\cup C^{-1}\cup\{(r+s-U)/(rs)\}.
\]
Indeed $F_K(1,Z)-1$ is monic of degree $d$ and vanishes at zero,
at $C^{-1}$ and at the indicated nonconstant root. Composing with
$J$ reduces to a map fixing $H$, and $rs\, C^{-1}=C$.
\end{proof}

\begin{prop}\label{stab}
Among the elements of $\GL_2(A)/\C^\times$ preserving the form
up to constant scaling, the stabilizer of $H$ identifies with
\[
 \{a\in\mu_d:a(K-\bar k)=K-\bar k\},\qquad
 \bar k=d^{-1}\sum_{k\in K}k .
\]
It acts freely on the extra vertices. This is the full projective
stabilizer unless \eqref{special} holds. In that case the full
group is trivial for $r+s\ne0$ and has order two for $r+s=0$.
\end{prop}
\begin{proof}
The affine action forces $b=(1-a)\bar k$. If $[X:Y]$ is extra,
fixing it would force $(1-a)X=bY$. Since $X,Y$ are coprime and
$Y$ is nonconstant this requires $a=1,b=0$.
In \eqref{special} an affine automorphism fixes the second full
vertex and so fixes its unique extra neighbour. A swap requires
an affine map from $K^*$ back to $K$. Its translation is zero by
the uniqueness of the second full vertex in the two coordinates.
Matching the moving centres gives $a(r+s-U)/(rs)=U$, hence
$r+s=0$ and $a=-rs=r^2$. Conversely $r^2 C^{-1}=C$ then, and
$(X,Y)\mapsto(r^2Y,X)$ realizes the swap and squares to a scalar.
\end{proof}

\section{Information lost by coarser observations}
\begin{prop}
Even in degree four, retaining the product of the row entries or
retaining just three individual entries does not in general determine
the unmarked equivalence class.
\end{prop}
\begin{proof}
Let $\mathrm i^2=-1$. With $V$ nonconstant take
\[
 K_1=\{0,\mathrm i,-\mathrm i,T\},\quad
 K_2(V)=\{0,-1,-\mathrm i,1+\mathrm i-\mathrm i V\}.
\]
The extra directions are $[1:T]$ and $[1:V]$. The products of
the factors are $1-T^4$ and $1-V^4$. For $V=T$ the product ideals
coincide. To lose one entry instead, put
$V=(1-\mathrm i)T/2+(\mathrm i-1)/2$. The first three entries for
$K_1$ have monic generators $1,T+\mathrm i,T-\mathrm i$.
For $K_2(V)$ they come from $1,1+V,1+\mathrm i V$, giving the
same three ideals.

For inequivalence, the discriminants of $F_K(Z,1)$ have expansions
\[
 \disc_1=-4T^6+O(T^4),\qquad
 \disc_2=-2\mathrm i\big(V^6+(-3+3\mathrm i)V^5+O(V^4)\big).
\]
For an explicit computation, write $f=Z^4+bZ^3+cZ^2+eZ+1$.
Expanding the Sylvester determinant of $f,f'$ gives
$\disc f=(4I^3-J^2)/27$, with
$I=12-3be+c^2$ and $J=72c+9bce-27e^2-27b^2-2c^3$.
Substituting the coefficients from the two products gives
\begin{align*}
 D_1&=-4T^6-23T^4+8T^2+144,\\
 D_2&=-2\mathrm i V^6+6(1+\mathrm i)V^5-3V^4+14(\mathrm i-1)V^3\\
    &\qquad+58\mathrm i V^2-76(1+\mathrm i)V+212 .
\end{align*}
For $V=aT+b$ the second ratio below is $(6b-3+3\mathrm i)/a$.
The ratios of the coefficients at degrees five and six in $T$
are $0$ for the first and $-3+3\mathrm i$ or $-12$ for the two
choices of the second. A change of basis and constant scaling
preserve this ratio. In particular no equivalence exists even
after forgetting the marks.
\end{proof}

\begin{prop}\label{lower}
In every degree $d\ge3$ even the product together with $d-2$
individual entries can fail to determine the unmarked class.
In degree three a single deletion can already lose the class.
\end{prop}
\begin{proof}
For a pair $R=\{r,s\}$ of distinct $d$th roots of unity take
\eqref{special} with $U=r+s-rsY$ for nonconstant $Y$.
The extra vertex $[1:Y]$ gives entries generated by
\begin{equation}\label{onerow}
       1,\quad 1-cY\ (c\in\mu_d\setminus R),\quad
                     (1-rY)(1-sY).
\end{equation}
Take $Y=T$ and compare $R=\{1,\xi\}$ with
$R'=\{\xi,\xi^2\}$ for primitive $\xi\in\mu_d$. Both products
are $1-T^d$, and $1$ and the $d-3$ common linear entries agree.
An affine equivalence would have zero translation by the unique
second full vertex, $R'=aR$ and $U'=aU$.
The coefficients of $T$ give $a^2rs=ars$, so $a=1$, impossible.
With the extra operation in Theorem~\ref{changes}, $U'$ would
have zero constant term, whereas $\xi+\xi^2\ne0$.

In degree three instead fix $C=\{1\}$ and take $Y=T$ and $2T-1$.
The entries $1$ and $(1-Y)$ agree as ideals. The moving centres
are $-1-T$ and $-2T$, and the only possible affine multiplier is
one. Replacing $-1-T$ by $-1-(-1-T)=T$ does not help.
\end{proof}
\paragraph{With just the basic directions.}
For any $d$ choose distinct real constants $b_i$ and take
$k_i=s b_iT$ with $s>0$. All pairwise determinant ideals on the
$d+1$ basic directions are independent of $s$. The discriminant
has the same nonzero constant term (specialize to $Z^d+1$),
but its leading coefficient varies as $s^{d(d-1)}$ by the root
description in Lemma~\ref{rec}. These forms are pairwise inequivalent.
This comparison uses only the designated basic observations.

\paragraph{Degrees alone on the extra row.}
Take $K=\{0\}\cup W\mu_{d-1}$, where $\mu_j$ denotes the $j$th
roots of unity, and $W=sT$, $s>0$. The extra direction
$[1:W^{d-1}]$ gives row generators up to units
$1$ and $1-\zeta W^d$ for $\zeta\in\mu_{d-1}$.
Their product is $1-W^{d(d-1)}$, so this direction has value one.
The slopes have nonzero Vandermonde product. All row degrees agree
across the family, yet the discriminant again separates its members.

\section{A specified list of solutions}\label{sec:list}
We now consider four explicit families from the companion
classification \cite{T15}. The arguments below establish statements
on this list directly. Only the extension to \emph{all} extra
solutions at the end requires the exhaustiveness assertion of
that manuscript.

Translate a distinguished centre to zero and take $W,P$
nonconstant. The nonzero offsets and a solution $[X_0:Y]$
are as follows.
\[
\begin{array}{c|l|l}
 &\text{Nonzero offsets}&(X_0,Y)\\ \hline
 \mathrm{I} & W\mu_{d-1} & (1,W^{d-1})\\
 \mathrm{II} & W(\mu_d\setminus\{1\}) & (W,1-W^d)\\
 \mathrm{III} & (\mu_d\setminus R)\cup(W\mu_m+t)&(1,Y_R)\\
 \mathrm{IV} & P,\ P^4-2P\quad(d=3) &(1-P^3,P^8-3P^5+3P^2)
\end{array}
\]
In III let $1\le m\le d-2$ and $R\subset\mu_d$ have size $m+1$.
For $m\ge3$ require a coset of $\mu_{m+1}$ in $\mu_d$. With $e_j$
the elementary symmetric functions of $R$, put
\[
 t=e_1/m,\qquad
 Y_R=\frac{e_m+(-1)^m(W^m-(-t)^m)}{e_{m+1}} .
\]
Thus $m=1$ gives \eqref{special} with $U=W+t$.
The cubic parameters in IV occur already in
Ziegler~\cite[p.~291, Conjecture~1]{Z07}, with
$\kappa=P$ and $\lambda=P^4-2P$.

\begin{lemma}\label{listed}
Each displayed solution has value one. A set of centres on this
list determines the type, distinguished centre and displayed extra
direction uniquely among list descriptions. In III it determines
$m,R$ in the translated coordinates.
\end{lemma}
\begin{proof}
For I use the product above. For II the product of the linear
factors is $W^d(1-Y^d)/(1-Y)=1-Y^d$. For III the identity needed is
\[
            (1-tY)^m-W^mY^m=\prod_{r\in R}(1-rY).
\]
As polynomials in a temporary variable the terms below degree $m$
agree by the definition of $t$ when $m=2$ and the coset condition
when $m\ge3$. The difference of the left and right sides is
$(-1)^m e_{m+1}Y^m(Y-Y_R)$. In IV put $x=1-P^3$, $v=PY=1-x^3$.
Then $P^4-2P=-P(1+x)$, and expansion gives
\[
 (1-x)x(x-v)(x+(1+x)v)+v^3=1-x.
\]
Division by $1-x=P^3$ proves the assertion.

The difference degrees separate I and II as a group (one positive
degree), III (zero and one positive degree) and IV (two positive
degrees). For I and II, suppose two distinct origins worked.
Normalize their difference to one, using ratios only. The other
points $z$ would satisfy $|z|=|z-1|=1$ since both normalized
differences are roots of unity. Thus $d\le4$ and $z$ must be a
primitive sixth root, which belongs to neither $\mu_{d-1}$ nor
$\mu_d$ in this range. At a fixed origin the ratio of distinct
offsets distinguishes the two groups of roots of unity. In I
the set gives $W^{d-1}$ and in II its negative sum gives $W$.

In III the single nonsingleton class modulo constants has size
$d-m$. For $m=1$ use Proposition~\ref{second}. For $m\ge2$ the
sum of the offsets is zero, so the distinguished centre is the
mean. The fixed offsets give $R$ and any moving one gives $W^m$.
Finally the shorter edge in IV has endpoints $0,P$. Using $P$ as
origin gives $-P,P^4-3P$, whereas the required second offset for
$-P$ is $P^4+2P$. Thus the origin and $P$ are determined.
\end{proof}

An affine automorphism fixes the distinguished centre by this
uniqueness and covariance of the list under multiplication by
$\mu_d$ (in IV use $a^4=a$). Its multiplier acts freely by its
cyclic group on the $d-1$ nonzero offsets. Its order divides both
$d-1$ and $d$, so it is trivial. Proposition~\ref{stab} then gives
the full projective stabilizer for every member of the list.

\section{Recovering one omitted entry}\label{sec:omit}
Fix $d$. We observe any $d-1$ individual ideals in arbitrary order,
with multiplicities. The full product, the omitted entry and
$([E,H])$ are all unknown.

\begin{theorem}\label{unrestricted}
For $d\ge5$ two admissible rows that agree after one deletion each
have identical full rows. The least number of arbitrary individual
entries guaranteeing recovery is $d-1$ for $d\ge5$ and $d$ for
$d=3,4$, both for the marked class and for the unmarked class.
\end{theorem}
\begin{proof}
Let $P$ be the product of the $d-1$ observed monic generators, and
let $p,r$ be the two proposed missing monic generators. By
Theorem~\ref{row} there are monic $Y,Z$ of respective degrees
$n\ge N>0$ after reordering, and $\beta,\gamma\in\C^\times$, with
\[
              Pp=Y^d-\beta,\qquad Pr=Z^d-\gamma .
\]
Set $\delta=n-N$, $m=\deg p$, $m'=\deg r$, so $m-m'=d\delta$.
By Lemma~\ref{gap}, a row at height $n$ has one short entry of
degree $a<n$ and the rest have degrees $n+e_j$ where $e_j\ge0$
and $\sum e_j=n-a$. In particular $m\le2n$ and $m'\le2N$.
Every observed generator is coprime to both $Y$ and $Z$.

Put $U=rY^d$, $V=pZ^d$, $C=U-V=\beta r-\gamma p$.
If $C=0$, monicity gives $p=r$. Suppose otherwise and set $h=\deg C$.
Since $U,V$ are distinct monic polynomials of equal degree in
characteristic zero, $U'V-UV'$ is nonzero. Even when $Y,Z$ have
a common factor, the product rule gives
\[
 U'V-UV'=Y^{d-1}Z^{d-1}
 \big((r'p-rp')YZ+d\,rp(Y'Z-YZ')\big).
\]
The same determinant equals $UC'-U'C$. Comparing degrees gives
\[
 (d-1)(n+N)\le dn+m'+h-1 .
\]
Hence
\begin{equation}\label{eq:gap5}
         (d-2)n+\delta+1\le m+h\le2m\le4n.
\end{equation}
This excludes $d\ge6$. For the remainder let $d=5$.

\paragraph{Three observed long entries.}
Since $2m>3n+\delta$, the first row has lost a long entry.
Its short entry $p_0$ has degree $a\le2n-m<N/2$, so it must be
the short entry of the second row as well. Write the other three
observations as $p_j$ of degree $n+e_j$, $1\le j\le3$. We have
\[
   a+\sum_{j=1}^3 e_j=2n-m<N/2,\qquad m'\ge N,\qquad N\ge3n/5,
\]
where the last inequality follows from $5\delta\le m\le2n$.
Use $p_0$ as reference in both rows. The congruences of
Theorem~\ref{row} give
\[
 p_j=u_jp_0+A_jY=v_jp_0+B_jZ,\quad u_j,v_j\in\C^\times,\quad
 \deg A_j=e_j,\quad\deg B_j=e_j+\delta.
\]

We claim that $Y,Z$ are coprime. Put $G_0=\gcd(Y,Z)$.
If $g=\deg G_0>0$, then $G_0^5\mid U-V$, so $5g\le h\le2n$.
Reduction modulo $G_0$ gives $u_j=v_j$ since $p_0$ is a unit
there. Hence $\operatorname{lcm}(Y,Z)$ divides $p_j-u_jp_0$.
Comparing degrees gives $n+N-g\le n+e_j$. The smallest $e_j$
is below $N/6$, so $g\ge N-e_j>5N/6\ge n/2$, a contradiction.

Now $u_j=v_j$ would require $e_j\ge N$, so we can divide
$A_jY-B_jZ=(v_j-u_j)p_0$ by $v_j-u_j$. The resulting coefficient
of $Y$ is the unique representative of $p_0Y^{-1}$ modulo $Z$
of degree below $N$. This also determines the coefficient of $Z$.
Thus there are common polynomials $A,B$ with
\begin{equation}\label{eq:plane5}
 AY-BZ=p_0,\qquad p_j\sim AY-c_jp_0,\qquad c_j=-u_j/(v_j-u_j).
\end{equation}
Here $\sim$ denotes association by a nonzero constant.
Theorem~\ref{row} excludes repeated generators, so the $c_j$ are
distinct. None is zero or one since $u_jv_j\ne0$. All $e_j$ equal
$e=\deg A<N/6$ and $\deg B=e+\delta$.
The bound $m'=2n-a-3e-5\delta\ge N$ gives
\begin{equation}\label{eq:size5}
                    a+3e+4\delta\le n .
\end{equation}
Modulo $p_j$ we have $AY=c_jp_0$, $BZ=(c_j-1)p_0$ and
$Y^5=\beta$, $Z^5=\gamma$. Taking fifth powers and eliminating
$p_0^5$ in the second congruence requires division only by nonzero
constants. We obtain
\begin{equation}\label{eq:cong5}
 p_j\mid p_0^5-\beta c_j^{-5}A^5,\qquad
 p_j\mid\gamma B^5-\beta((c_j-1)/c_j)^5 A^5 .
\end{equation}

\paragraph{The case $5a<n+e$.}
Since $5e<n+e=\deg p_j$, the first dividend in \eqref{eq:cong5}
must be zero. Write $p_0=cA$ with $c\in\C^\times$.
As $p_0$ is coprime to $Z$, so is $A$. Hence $D=B/A$ is polynomial and
$DZ=Y-c$. Put $\xi_j=c_jc$. Then $\xi_j^5=\beta$ and
$p_j\sim A(Y-\xi_j)$, so $Y-\xi_j\mid Z^5-\gamma$.
Reducing $(DZ)^5=(Y-c)^5$ modulo $Y-\xi_j$ gives
$\gamma D^5\equiv(\xi_j-c)^5$. If $D$ is constant, $|\xi_j-c|$
is independent of $j$. This would put three distinct points on two
circles with different centres.

If $D$ is nonconstant, it has degree $\delta$, and
\[
       D^5-(\xi_j-c)^5/\gamma=Q_j(Y-\xi_j).
\]
The dividend is nonzero, so
$0\le\deg Q_j=5\delta-n\le n/4<n$ by \eqref{eq:size5}.
Subtract two of the equations. If the quotients differed,
their difference times $Y$ would have degree at least $n$, while
every remaining term has degree below $n$. Thus they agree.
Since the $\xi_j$ are distinct, their common quotient is a nonzero
constant $\lambda$. At any zero of $D$ we have $Y=c$. Substitution
gives $(\xi_j-c)^5/\gamma=\lambda(\xi_j-c)$. Since $c_j\ne1$,
we get $(\xi_j-c)^4=\lambda\gamma$ for all $j$, again impossible
by the two circles.

\paragraph{The case $5a\ge n+e$.}
Now $a>e$. If $\delta>0$, the second dividend in \eqref{eq:cong5}
has degree exactly $5(e+\delta)$, so $5(e+\delta)\ge n+e$.
Together with \eqref{eq:size5} this forces equality in both degree
bounds, since
\[
 5n\ge5a+15e+20\delta\ge n+e+15e+4(n-4e)=5n.
\]
In particular $5a=5(e+\delta)=n+e$ and $m'=N$.
The first divisibility in \eqref{eq:cong5} now gives
\[
           p_0^5-\beta c_j^{-5}A^5=\kappa(AY-c_jp_0).
\]
Since $p_0,Y$ are monic and $a>e$, the leading coefficients
give $\kappa=1/\lc A$ independently of $j$. Subtracting the
equations for $i\ne j$ yields
\[
 \beta(c_j^{-5}-c_i^{-5})A^5=\kappa(c_j-c_i)p_0 .
\]
The right side is nonzero. Hence $p_0\sim A^5$, giving $a=5e$ with
$e>0$, $n=24e$ and $\delta=4e$. Substitution yields $A^5\mid AY$,
so $A^4\mid Y$, contradicting coprimality of $p_0$ and $Y$.

Finally, if $\delta=0$, the second dividend in \eqref{eq:cong5}
has degree below $n+e$ and vanishes. Thus $A,B$ are proportional
and \eqref{eq:plane5} gives $A=B$ by monicity of $Y,Z$.
Now $Y-Z=p_0/A$ has degree $a-e>0$. At any of its zeros $p_0$
vanishes, giving $\beta=\gamma$ since $p_0\mid P$. Thus
$C=-\beta(Y^5-Z^5)/P$. The leading term of $(Y^5-Z^5)/(Y-Z)$
is $5T^{4n}$, so
\[
 h=\deg(Y^5-Z^5)-\deg P=4n+a-e-(3n+3e+a)=n-4e.
\]
This gives $m+h=3n-a-7e\le3n$, contradicting \eqref{eq:gap5}.

Thus the missing entry is unique. Theorem~\ref{row} gives the marked
class. The lower bounds follow from Proposition~\ref{lower} and the
quartic example in Section~4.
\end{proof}

\paragraph{Input checks for both recovery procedures.}
Assume $d\ge5$. We use exact coefficient arithmetic and equality
tests. Reject an observation containing the zero ideal. Let $P$
be the product of the $d-1$ observed monic generators and put
$s=\deg P$. For a valid completion with missing degree $m$ and
height $n$ we have $s=dn-m$ and $0\le m\le2n$. Thus
\[
  \max(1,\lceil s/d\rceil)\le n\le\lfloor s/(d-2)\rfloor .
\]
Reject an empty range, in particular $s=0$, before either procedure.

\paragraph{Recovery by elimination.}
For each height $n$ in this range take monic unknowns $Y,p$ of
degrees $n,dn-s$
and impose $Pp=Y^d-\beta$, $\beta\ne0$, and tests 2 and 3 of
Theorem~\ref{row} with $Q=Y$. The first test follows automatically.
These are finite polynomial conditions on coefficients, since division
is by monic polynomials. Split each nonvanishing requirement into
the possible choices of a nonzero coefficient and adjoin an inverse
for that coefficient. This produces finitely many polynomial systems.

Discard inconsistent systems by a Gr\"obner basis test over $\C$.
For a consistent system, Theorem~\ref{unrestricted} fixes $p$.
If $dn=s$ then $p=1$. Otherwise eliminate all variables except
one coefficient $u$ of $p$ at a time. If its unique value is $u_0$,
then $u-u_0$ vanishes on the solution set. By the Nullstellensatz
some positive power of $u-u_0$ lies in the ideal of the system.
The monic generator of the elimination ideal in $\C[u]$ is therefore
$(u-u_0)^j$ for some $j\ge1$. Its coefficient of $u^{j-1}$ is
$-ju_0$, which recovers $u_0$ by field arithmetic. If no system
is consistent, the observation admits no completion.

\paragraph{Recovery by univariate factorization.}
For $d\ge5$ and $s>0$, exact factorization over $\C$ gives a
second finite procedure. Write
$P=\prod_{\ell=1}^b(T-\alpha_\ell)^{s_\ell}$ with distinct roots,
combining the multiplicities of shared factors across all entries.
A valid completion has $Y^d\equiv\beta\pmod P$ and
$s=dn-m\ge(d-2)n>n=\deg Y>0$.
Put $c=Y(\alpha_1)$, so $c^d=\beta\ne0$. For each $\ell$ we have
\[
  Y/c\equiv \eta_\ell\pmod{(T-\alpha_\ell)^{s_\ell}},
  \qquad \eta_\ell\in\mu_d,\quad \eta_1=1 .
\]
Indeed exactly one factor of $\prod_{\eta\in\mu_d}(Y/c-\eta)$
vanishes at $\alpha_\ell$. It must carry the full multiplicity
$s_\ell$ or more.

For each of the $d^{b-1}$ choices, take the Chinese remainder
representative $R$ of degree less than $s$. Discard constants
and degrees outside the height range. In particular, if $b=1$,
the sole representative is $1$ and no completion exists.
For a valid choice $R=Y/c$ by the degree bound. Monicity recovers
$c=1/\lc R$, $Y=cR$ and $\beta=c^d$. Since $R^d\equiv1\pmod P$,
the quotient $p=(Y^d-\beta)/P$ is a monic polynomial.
Apply all three tests of Theorem~\ref{row} to the proposed full
row. Every valid completion is tested, and
Theorem~\ref{unrestricted} gives at most one missing entry.
If every choice fails, the observations are inadmissible.
Both procedures work independently of the list in
Section~\ref{sec:list}. We make no claim of polynomial running time.
For observations from the list we can avoid both general elimination
and univariate factorization.

\subsection*{Explicit reconstruction on the list}

\begin{prop}\label{omit}
For $d\ge5$ and an observation arising from the displayed solutions
of Section~\ref{sec:list}, the missing entry can be recovered by
polynomial arithmetic, extraction of polynomial parts at infinity
and finitely many trials among roots of unity.
\end{prop}
\begin{proof}
For $d\ge5$ only I--III occur. Write $w=\deg W$ in each description.
The following table gives the full degrees and multiplicities,
with a superscript in parentheses recording multiplicity.
\[
\begin{array}{c|lll}
 \mathrm{I}&0&(dw)^{(d-1)}\\
 \mathrm{II}&w&((d+1)w)^{(d-1)}\\
 \mathrm{III}&0&(mw)^{(d-1-m)}&((m+1)w)^{(m)}
\end{array}
\]
In III there are at least two entries of degree $mw$ before
deletion. Indeed $m=d-2\ge3$ would require $d-1\mid d$.

An invertible complex affine map taking three distinct points of
the unit circle to that circle has translation zero. Indeed the
image circle is determined by three points.

\paragraph{No unit among the observations.}
With one observed degree we can have I or II after deleting the
shortest entry. In I the remaining generators $1-\zeta W^d$
are pairwise coprime. In II all generators share $W$.
With two positive degrees, the larger divided by the smaller is
$d+1$ in II and at most two in III. Thus the type is determined.
In I and III restore the unit. In II the shorter entry is present
exactly when two degrees occur. The gcd of the observed generators
recovers $W$ up to scalar, since the longer entries are generated by
\[
           W(W^d-\delta),\qquad
           \delta\in\{1-\zeta^{-1}:\zeta\in\mu_d,\ \zeta\ne1\}.
\]
For two completions write $W'=cW$. At least $d-2\ge3$ longer
entries agree, so multiplication by $c^d$ takes three distinct
points of the circle with centre $1$ and radius $1$ back to that
circle. Its image centre is $c^d$, hence $c^d=1$ and the rows agree.
For explicit recovery take the monic gcd $V$ and write $W=\lambda V$.
For a monic longer entry $p$, we have
$p=V(V^d-\delta/\lambda^d)$. Try the finitely many values
$\lambda^d=\delta/(V^d-p/V)$ from the display. Each determines
all the monic generators, so we can compare the entire observed
multiset without extracting $\lambda$.

\paragraph{The unit is observed.}
Suppose only one positive degree remains. Either we have I, or
we have III with $m=1$ and the quadratic entry of \eqref{onerow}
omitted. These cases cannot agree. In I the nonunit ideals have generators
$W^d-\eta$ for distinct $\eta\in\mu_{d-1}$. In the other case
they have generators $Y'-\nu$ with $\nu\in\mu_d$.
Equality of ideals gives $Y'=aW^d+b$ and $\nu=a\eta+b$ on all
matched entries, since comparison of leading coefficients fixes
the same $a$. At least three matches force $b=0$, but the ratio
of distinct matched phases cannot belong to both groups.

To test I, choose a monic nonunit generator $p$. First require
$d\mid\deg p$, so the monic Laurent root exists in $\C((T^{-1}))$.
Set $V=[p^{1/d}]_+$ and $h=V^d-p$. In I we have $V=W/\lc W$
and $h\in\C^\times$. Check that $h$ is a nonzero constant and that
the observed nonunit generators form a submultiset of
\[
                    \{V^d-h\eta:\eta\in\mu_{d-1}\}.
\]
These conditions suffice, since taking $W=\lambda V$ with
$\lambda^d=h^{-1}$ realizes exactly this set together with the unit.
The set itself requires no choice of $\lambda$. If any test for I
fails, including divisibility of the degree, the list promise forces
III with $m=1$.

It remains to compare two completions in III. If both positive
degrees occur, their ratio determines $m$, and the multiplicities
determine which degree was deleted. The one-degree case just
considered within III has $m=1$. At least one generator of
degree $mw$ is matched in all cases. Thus $Y'=aY+b$, $a\ne0$,
sending each matched linear level $c^{-1}$ to a level in $\mu_d$.

For $m=1$ a matched quadratic entry also sends its two levels
$r^{-1},s^{-1}$ to the corresponding unordered pair by
\eqref{onerow}. Here substitution of a nonconstant polynomial
into a one-variable polynomial is injective. Whether or not the
quadratic is observed, at least $d-2$ distinct levels are matched.
Thus $b=0$ and $a\in\mu_d$. To find $Y$, use two retained linear
entries (there are at least $d-3\ge2$). Try distinct levels
$\eta_1,\eta_2\in\mu_d$ and solve
$Y=\eta_1+y p_1=\eta_2+y p_2$ for $y=\lc Y$, with $p_1,p_2$
their monic generators. Check the resulting list \eqref{onerow}
over all missing pairs of phases.

For $m\ge2$ we can compute $Y^d$ directly. Write $V=W/\lc W$
and $Y=\nu+\Gamma V^m$ with $\Gamma\ne0$. A monic entry of degree
$mw$ has the form
\[
           p=V^m+q,\qquad q=(\nu-\eta)/\Gamma,
           \quad \eta\in\mu_d.
\]
Thus $V=[p^{1/m}]_+$ and $q=p-V^m$ are known, even when $q=0$.
At least one longer entry is retained. Its monic generator is
proportional to $1-(t+\zeta W)Y$. When written as a polynomial in
$V$, the coefficient $b_1$ of $V$ is $\nu/\Gamma$ by comparison
with the leading term of degree $m+1$ in $V$. This representation
is unique and is found by successive leading-term subtraction.
Since $m\ge2$ the degree-one term is distinct from the term
of degree $m$. Consequently
\[
      b_1-q=\eta/\Gamma\ne0,\qquad
      Y^d=\left(\frac{V^m+b_1}{b_1-q}\right)^d.
\]

Thus in III the products $1-Y^d$ agree, so division by the observed
entries recovers the omitted ideal. This division is in principal
ideals, or equivalently uses the monic associate of $1-Y^d$.
This procedure uses the list only for the explicit formulas.
Uniqueness beyond the list follows from Theorem~\ref{unrestricted}.
\end{proof}

\section{Counting parameter families}
Bound the degrees of differences by an integer $D\ge1$ and let
$V_D=\{p\in A:\deg p\le D\}$. Take ordered tuples modulo translation
by setting the first centre to zero. Work in the open subset of
$V_D^{d-1}$ with distinct centres and some nonconstant difference.
All component assertions concern reduced sets of complex points.
Let $r_m$ count allowed sets $R$ in III. It equals $\binom d{m+1}$
for $m=1,2$ in range, and otherwise equals $d/(m+1)$ if $m+1\mid d$
and zero if not. A family includes the entire nonconstant parameter
range. We count the components of the listed locus and then
their images under the two equivalence relations. We identify
families when their images agree.

\begin{prop}
For types I--III we count labelled components, their distinct
unlabelled images and their distinct family images under unmarked
basis equivalence, respectively. The counts are
\begin{align*}
 A_d&=d(d-2)!+d!+\sum_{m=1}^{d-2}(d!/m)r_m,\\
 B_d&=2+\sum_{m=1}^{d-2}r_m,\\
 N_d&=\tau(d)+\lfloor(d^2-1)/6\rfloor,
\end{align*}
where $\tau$ counts positive divisors. For $d=3$ and $D\ge4$
add $6,1,1$ respectively for IV.
\end{prop}
\begin{proof}
With the distinguished label at zero each assignment in I--III
is an affine embedding $W\mapsto vW+w$ of $V_D$, $v\ne0$.
Changing the origin label is linear on difference tuples. Removing
constant parameters gives exactly the intersection with the open
set. In IV the corresponding closed graph before removal is over
$V_{\lfloor D/4\rfloor}$, with three choices of distinguished label
and two of lower offset. Lemma~\ref{listed} separates types and
distinguished labels. In III the fixed offsets determine $R$.
For each distinguished label the $(d-1)!$ assignments are identified
only by the common rotations in $\mu_{d-1}$ in I or $\mu_m$ in III.
One moving coordinate determines $W$ up to this phase. In II the
negative sum recovers $W$. This proves the labelled count, since
the resulting distinct images are disjoint, relatively closed and
irreducible. Forgetting labels leaves one family per type and,
within III, one per $R$.

Rotating by $a\in\mu_d$ sends $R$ to $aR$ and preserves the full
parameter ranges (in IV use $a^4=a$). The extra swap keeps $R$
fixed and preserves the range of $U$. Thus one equivalence between
members identifies the entire ranges. Pairs have $\lfloor d/2\rfloor$
rotation orbits. For $d\ge4$ triples have
$\binom d3/d+(2/3)\mathbf1_{3\mid d}$ orbits by Burnside's formula.
The identity fixes all triples. Among nonidentity rotations, only
the two of order three, when present, fix triples, each fixing
$d/3$ cosets. Each proper divisor $h\ge4$ of $d$ gives
one coset orbit. Adding I and II gives
\[
 \tau(d)+(d^2-1)/6-\tfrac12\mathbf1_{2\mid d}
                    -\tfrac13\mathbf1_{3\mid d}.
\]
Reduction modulo six gives the floor. For $d=3$ the two initial
types and one pair orbit give three linear families directly.
\end{proof}

\section{Scope of the classification input}
\emph{Exhaustiveness hypothesis.} For every set $K$ of centres as in
Lemma~\ref{rec} and every extra solution direction relative to
$H=[1:0]$, translation by one of the centres puts the offsets
and the direction together in the list in
Section~\ref{sec:list}. This is the necessity assertion of the
classification theorem in \cite{T15}. It is not proved here.

Under this hypothesis Lemma~\ref{listed} implies that a fixed
presentation has at most one extra direction. It is isolated in
II and IV and adjacent only to the distinguished basic neighbour
in I and III by Lemma~\ref{gap}. The explicit recovery formulas in
Proposition~\ref{omit} then apply to all admissible rows in degree at
least five, and the counts in Section~7 exhaust the locus with an extra
solution. Without this hypothesis the counts concern the specified
families only. The full-row test, Theorem~\ref{unrestricted}, the
changes of presentation, Proposition~\ref{stab} and the counterexamples
are independent of the classification input.

\paragraph{Provenance.}
Recognition and the original changes of presentation appear in
\cite{T12}, the parameter counts in \cite{T13}, and the list and
geometric uniqueness argument in \cite{T15}. The determinant
degree gap above gives a proof of the changes of presentation
independent of exhaustiveness.
\section*{AI-use disclosure}
This manuscript was primarily generated with the assistance of AI. Independent human verification is not claimed.

\end{document}